\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[margin=30mm]{geometry}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\depth}{depth}
\newcommand{\cO}{\mathcal{O}}

\title{An absolutely integrally closed local ring which is not fppf-local}
\author{}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Over every countable field we construct a local algebra in which every monic polynomial splits, together with a finite free algebra of rank three whose structure map has no retraction.
The construction adjoins roots one at a time to a regular local ring of dimension four.
Grothendieck's parafactoriality theorem ensures that a retraction at any finite stage would give a linear factor of a binary cubic whose coefficients form a system of parameters.
Krull's height theorem rules out such a factor.
Consequently the local ring is not fppf-local.
This answers a question of Schr\"oer, and it refutes Wraith's conjecture that the fppf topos classifies algebraically closed local rings when algebraic closedness is read as the splitting of monic polynomials.
\end{abstract}

\section{The question}

All rings are commutative and have an identity element.
A ring \(A\) is \emph{absolutely integrally closed} if every monic polynomial of positive degree in \(A[T]\) has a root in \(A\).
Division by a monic linear polynomial and induction on the degree show that this is equivalent to every monic polynomial splitting into linear factors.
A local ring \(A\) is \emph{fppf-local} if every faithfully flat, finitely presented \(A\)-algebra \(C\) admits an \(A\)-algebra homomorphism \(C\to A\).
Geometrically, this says that every fppf cover of \(\Spec A\) by a single affine scheme has a section.
Every fppf-local ring is absolutely integrally closed.
Indeed, for a monic \(g\in A[T]\) of positive degree, the algebra \(A[T]/(g)\) is finite free of rank \(\deg g\), and a retraction sends the class of \(T\) to a root of \(g\).

Schr\"oer asks whether the converse holds for local rings \cite[p.~433]{Schroer2017}.
Wraith conjectured that the fppf topos classifies algebraically closed local rings, leaving the sense of algebraic closedness open \cite[p.~743]{Wraith1979}.
On Blechschmidt's reading, algebraic closedness here means that every monic polynomial splits \cite[\S21.2]{Blechschmidt2017}.
Topos-theoretically, an fppf-local ring is by definition a model of the theory classified by the big fppf topos.
Unwinding the definition of the fppf topology shows that this theory is axiomatised by the lifting property above.
Blechschmidt makes the axioms elementary by writing them as explicit coherent axioms in the language of rings \cite[Lemma~21.8]{Blechschmidt2017}.
With the same generic ring, Wraith's conjecture would therefore identify the fppf-local rings with the local rings in which every monic polynomial splits, and so answer Schr\"oer's question affirmatively.
The following theorem answers the question negatively.
It thereby refutes Wraith's conjecture on Blechschmidt's reading, although Wraith's qualifier ``in an appropriate sense'' leaves room for a stronger notion of algebraic closedness.

\begin{theorem}\label{thm:main}
Let \(F\) be a countable field.
There exist an absolutely integrally closed local \(F\)-algebra \(A\) and a commutative \(A\)-algebra \(C\), free of rank three as an \(A\)-module, for which there is no \(A\)-algebra homomorphism \(C\to A\).
In particular, \(A\) is not fppf-local.
The residue field of \(A\) is an algebraic closure of \(F\).
In particular, such counterexamples to fppf-locality exist in characteristic zero and in every prime characteristic.
\end{theorem}

The algebra \(C\) will be the cubic algebra of a binary cubic form.
We begin with the four coefficients as independent parameters at the origin of affine four-space.
A retraction of the cubic algebra determines a matrix whose rows span a line bundle off the closed point.
Trivialising this line bundle gives a factorisation of the cubic into a linear form and a quadratic form.
The obstruction is that the coefficients of the linear factor, or those of the quadratic factor, would then cut out the closed point with at most three equations.
We shall see that the same obstruction persists after each monic root adjunction in the construction of \(A\).

\section{The cubic algebra and its obstruction}\label{sec:cubic-obstruction}

Let \(B\) be a ring and let \(f=ax^3+bx^2y+cxy^2+dy^3\) be a binary cubic form over \(B\).
The cubic algebra \(R(f)\) has \(B\)-basis \(1,\omega,\theta\) and the multiplication table
\begin{equation}\label{eq:cubic-table}
 \omega\theta=-ad,\qquad
 \omega^2=-ac+b\omega-a\theta,\qquad
 \theta^2=-bd+d\omega-c\theta
\end{equation}
of the Delone--Faddeev construction \cite[p.~1304, (3)]{Wood2012}.
For completeness, the table defines a commutative bilinear multiplication on the free module with \(1\) as identity.
Up to commutativity, associativity reduces to the two mixed triples of basis elements, for which substitution from \eqref{eq:cubic-table} gives
\[
 \begin{aligned}
 (\omega^2)\theta
   &=-ac\theta-abd-a(-bd+d\omega-c\theta)
    =-ad\omega=\omega(\omega\theta),\\
 \omega(\theta^2)
   &=-bd\omega+d(-ac+b\omega-a\theta)+acd
    =-ad\theta=(\omega\theta)\theta
 \end{aligned}
\]
as required.
The table also presents \(R(f)\) as a \(B\)-algebra on the two generators \(\omega,\theta\).
Indeed, the three relations reduce every monomial to a linear combination of \(1,\omega,\theta\), and these elements are independent in the free module just constructed.
The table is defined over \(\mathbb Z[a,b,c,d]\), so for every ring map \(B\to B'\) the algebra \(R(f)\otimes_BB'\) is the cubic algebra of the image of \(f\) in \(B'[x,y]\).

The images \(\lambda,\mu\in B\) of \(\omega,\theta\) under a retraction satisfy
\begin{equation}\label{eq:cubic-retraction}
 \lambda\mu=-ad,\qquad
 \lambda^2=-ac+b\lambda-a\mu,\qquad
 \mu^2=-bd+d\lambda-c\mu
\end{equation}
and conversely every solution of these equations defines a \(B\)-algebra map \(R(f)\to B\).
These equations say precisely that the \(2\times2\) minors of
\[
 M(\lambda,\mu)=
 \begin{pmatrix}
 a & \lambda\\
 \mu & -d\\
 \lambda-b & -(\mu+c)
 \end{pmatrix}
\]
vanish.
Indeed, the determinants for the pairs of rows \((1,2),(1,3),(2,3)\) are respectively the right-hand sides of \eqref{eq:cubic-retraction} minus the left-hand sides.
The entries of \(M(\lambda,\mu)\) generate an ideal containing \(a,b,c,d\), since \(b=\lambda-(\lambda-b)\) and \(c=(\mu+c)-\mu\).

Suppose that \(M(\lambda,\mu)=vw^{\mathsf T}\) for columns \(v\in B^3\) and \(w\in B^2\).
Comparing the entries gives \(a=v_1w_1\), \(b=v_1w_2-v_3w_1\), \(c=-v_2w_1-v_3w_2\), and \(d=-v_2w_2\).
These are the four coefficient identities in the factorisation
\begin{equation}\label{eq:cubic-factor}
 f=(w_1x+w_2y)(v_1x^2-v_3xy-v_2y^2)
\end{equation}
in \(B[x,y]\).

There is a geometric description of the universal cubic cover, the spectrum of \(R(f)\) for the generic cubic over \(F[a,b,c,d]\), where \(F\) is a field.
Over \(F\), the six entries of \(M(\lambda,\mu)\) give a new linear coordinate system on the affine space with coordinates \(a,b,c,d,\lambda,\mu\).
In these coordinates the three relations \eqref{eq:cubic-retraction} are the minors of a generic \(3\times2\) matrix.
Thus the total space of the cover is the affine cone over the Segre embedding of \(\mathbb P^2_F\times\mathbb P^1_F\) in \(\mathbb P^5_F\).
Its finite flat map to \(\mathbb A^4_F\) records the four cubic coefficients.
By \eqref{eq:cubic-factor}, the induced map \(\mathbb P^2_F\times\mathbb P^1_F\to\mathbb P^3_F\) sends a quadratic form and a linear form to their product.
Away from the vertex the rows span the line represented by the \(\mathbb P^1_F\) coordinate.
It is the pullback of this line along a putative section that we shall trivialise on the punctured base.

\begin{lemma}\label{lem:rank-one-matrix-factorisation}
Let \((B,\mathfrak m)\) be a Noetherian local ring and put \(U=\Spec B\smallsetminus\{\mathfrak m\}\).
Suppose that \(\depth B\geq2\) and \(\Pic(U)=0\).
Let \(M=(m_{ij})\) be an \(r\times s\) matrix over \(B\) with vanishing \(2\times2\) minors.
If for each \(\mathfrak p\in U\) some entry \(m_{ij}\) lies outside \(\mathfrak p\), then \(M=vw^{\mathsf T}\) for some \(v\in B^r\) and \(w\in B^s\).
\end{lemma}

\begin{proof}
Write \(r_i\) for the \(i\)-th row, regarded as a section of \(\cO_U^s\), and let \(L\subseteq\cO_U^s\) be the subsheaf generated by the rows.
The opens \(U\cap D(m_{ij})\) cover \(U\).
On \(U\cap D(m_{ij})\) the minor identities give \(r_k=(m_{kj}/m_{ij})r_i\) for every \(k\).
Moreover \(r_i\) freely generates \(L\) there, since its \(j\)-th coordinate is a unit.
Thus \(L\) is invertible, and \(\Pic(U)=0\) gives a global generator \(w\).
Each \(r_i\) is a unique multiple \(v_iw\), with \(v_i\in\Gamma(U,\cO_U)\).

The restriction \(B\to\Gamma(U,\cO_U)\) is an isomorphism.
Indeed, its kernel and cokernel are \(H^0_{\mathfrak m}(B)\) and \(H^1_{\mathfrak m}(B)\), respectively, and both vanish by the depth assumption \cite[Tags 0BK0 and 0AVZ]{stacks}.
We can therefore regard the \(v_i\) and the coordinates of \(w\) as elements of \(B\), and the row equalities give \(M=vw^{\mathsf T}\) over \(B\).
\end{proof}

\begin{lemma}\label{lem:parameter-cubic-no-linear-factor}
Let \((B,\mathfrak m)\) be a Noetherian local ring.
Suppose that the coefficients of a binary cubic \(f\) generate an \(\mathfrak m\)-primary ideal.
If \(f=\ell q\) for a linear form \(\ell\) and a quadratic form \(q\), then \(\dim B\leq3\).
\end{lemma}

\begin{proof}
For a form \(h\), write \(c(h)\) for its coefficient ideal.
Modulo any prime \(\mathfrak p\) of \(B\), the product \(\ell q\) is zero if and only if one of its factors is zero, since \((B/\mathfrak p)[x,y]\) is a domain.
Hence
\[
 V(c(\ell))\cup V(c(q))=V(c(f))=\{\mathfrak m\}
\]
in \(\Spec B\).
Since \(\mathfrak m\) lies in one of these closed sets, at least one of \(c(\ell),c(q)\) has radical \(\mathfrak m\).
The former has two generators and the latter has three, so Krull's height theorem gives \(\dim B=\operatorname{ht}(\mathfrak m)\leq3\).
\end{proof}

\begin{proposition}\label{prop:obstruction}
Let \((B,\mathfrak m)\) be a four-dimensional Noetherian local ring of depth at least two with \(\Pic(\Spec B\smallsetminus\{\mathfrak m\})=0\).
If \(a,b,c,d\) form a system of parameters and \(f=ax^3+bx^2y+cxy^2+dy^3\), then there is no \(B\)-algebra map \(R(f)\to B\).
\end{proposition}

\begin{proof}
Suppose that a retraction exists and let \(\lambda,\mu\) be the images of \(\omega,\theta\).
The minors of \(M(\lambda,\mu)\) vanish by \eqref{eq:cubic-retraction}.
Its entries generate an ideal containing the parameter ideal, so at every prime distinct from \(\mathfrak m\) some entry is invertible in the local ring.
By Lemma~\ref{lem:rank-one-matrix-factorisation}, \(M(\lambda,\mu)=vw^{\mathsf T}\).
Equation~\eqref{eq:cubic-factor} gives a linear factor of \(f\).
Since \(c(f)=(a,b,c,d)\) is \(\mathfrak m\)-primary, Lemma~\ref{lem:parameter-cubic-no-linear-factor} gives \(\dim B\leq3\), a contradiction.
\end{proof}

\section{Adjoining all monic roots}\label{sec:construction}

Let \(F\) be a countable field, let \(B_0=F[a,b,c,d]_{(a,b,c,d)}\), and put \(I=(a,b,c,d)B_0\).
Starting with \(B_0\), we form a sequence of local \(B_0\)-algebras.
At each step, given a local ring \((B,\mathfrak m)\) and a monic polynomial \(g\in B[T]\) of positive degree, form \(D=B[T]/(g)\) and take \(B'=D_{\mathfrak n}\) at a maximal ideal \(\mathfrak n\) above \(\mathfrak m\).
Such an ideal exists since \(D/\mathfrak m D\) is a nonzero finite-dimensional algebra over \(B/\mathfrak m\).
The map \(B\to B'\) is local, and the class of \(T\) gives a root of \(g\) in \(B'\).

\begin{lemma}\label{lem:stages}
Every ring \(B\) obtained by finitely many such steps is a four-dimensional Noetherian local ring and a complete intersection, in the sense that its completion is the quotient of a complete regular local ring by a regular sequence \cite[Tag 0F2C]{stacks}.
The images of \(a,b,c,d\) form a regular sequence and a system of parameters in \(B\).
\end{lemma}

\begin{proof}
The assertions hold in the regular local ring \(B_0\).
Suppose they hold in \(B\), and form \(B'=D_{\mathfrak n}\) as above.
Since \(D\) is free over \(B\) and \(B'\) is a localisation of \(D\), the local map \(B\to B'\) is flat.
Consequently \(a,b,c,d\) remain a regular sequence in \(B'\), since \(B'/IB'\) is nonzero because the map is local.
Moreover \(B'/IB'\) is a localisation of \((B/IB)[T]/(\bar g)\), which is finite over the Artinian ring \(B/IB\).
Thus \(B'/IB'\) is Artinian local and \(IB'\) is primary to the maximal ideal.
The regular sequence gives \(\dim B'\geq 4\), and Krull's height theorem applied to \(IB'\) gives \(\dim B'\leq 4\).

For the complete-intersection assertion, we first exhibit each stage as a quotient of a regular local ring by a regular sequence.
This holds for \(B_0\) with the empty sequence.
Given such a presentation \(B=P/(h_1,\ldots,h_r)\), lift \(g\) to a monic polynomial \(\widetilde g\in P[T]\) and let \(\mathfrak q\) be the inverse image of \(\mathfrak n\) in \(P[T]\).
Then
\[
 B'\cong P[T]_{\mathfrak q}/(h_1,\ldots,h_r,\widetilde g)
\]
with \(P[T]_{\mathfrak q}\) regular local.
The sequence \(h_1,\ldots,h_r\) stays regular under polynomial extension, and the image of \(\widetilde g\) in \(B[T]\) is a non-zero-divisor because it is monic.
Localising preserves regularity of the extended sequence, since every one of its elements belongs to \(\mathfrak q\).
Finally, if \(B=P/(h_1,\ldots,h_r)\) with \(P\) regular local and \(h_1,\ldots,h_r\) a regular sequence, then \(\widehat B=\widehat P/(h_1,\ldots,h_r)\widehat P\).
The completion \(\widehat P\) is a complete regular local ring, and the sequence remains regular in it because \(P\to\widehat P\) is faithfully flat.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We choose the polynomials at successive stages so that every monic polynomial over the limit acquires a root.
Each stage is countable, since polynomial rings in finitely many variables over countable rings, their quotients and their localisations are countable.
As soon as \(B_j\) has been constructed, enumerate its monic polynomials of positive degree as \(g_{j,0},g_{j,1},\ldots\).
List the pairs \((j,k)\) of nonnegative integers by increasing \(j+k\), breaking ties by increasing \(j\), and start numbering the list at zero.
If \((j,k)\) is the \(n\)-th pair, then \(j\leq n\).
Apply the preceding construction to the image of \(g_{j,k}\) in \(B_n[T]\) to obtain \(B_{n+1}\).

Put \(A=\varinjlim_n B_n\).
The transition maps are local, so the union of the images of the maximal ideals is a proper ideal of \(A\), and every element outside it is represented by a unit.
Thus \(A\) is local.
Given a monic polynomial of positive degree over \(A\), lift its lower coefficients to a common \(B_j\) and keep its leading coefficient equal to \(1\).
The resulting polynomial is one of the \(g_{j,k}\), so it acquires a root at a later stage.
It follows that \(A\) is absolutely integrally closed.
At each step \(B\to D_{\mathfrak n}\), the residue field \(D/\mathfrak n\) is finite over \(B/\mathfrak m\), since it is a quotient of \(D/\mathfrak m D\).
The residue field of \(A\) is the union of these residue fields, hence algebraic over \(F\).
It is algebraically closed, since a monic polynomial over it lifts to a monic polynomial over \(A\) and a root reduces to a root.

Let \(f=ax^3+bx^2y+cxy^2+dy^3\) over \(B_0\).
For each \(n\), Lemma~\ref{lem:stages} shows that \(B_n\) is a four-dimensional complete intersection with \(\depth B_n=4\).
By Grothendieck's parafactoriality theorem, the Picard group of the punctured spectrum of \(B_n\) is trivial \cite[Exp.~XI, Th\'eor\`eme~3.13(ii)]{SGA2}, \cite[Tag 0F2I]{stacks}.
Since \(a,b,c,d\) are still a system of parameters in \(B_n\), Proposition~\ref{prop:obstruction} shows that there is no \(B_n\)-algebra map \(R(f)\otimes_{B_0}B_n\to B_n\).

Finally, take \(C=R(f)\otimes_{B_0}A\).
A retraction would give elements \(\lambda,\mu\in A\) satisfying \eqref{eq:cubic-retraction}.
Lift the two elements to a common stage \(B_j\).
Each of the three equations holds at some later stage by the definition of the filtered colimit, so they all hold at the largest of those three indices.
This would give a retraction over that stage, contrary to the previous paragraph.
The algebra \(C\) is finite free of rank three and its multiplication table gives a finite presentation, so \(\Spec C\to\Spec A\) is an fppf cover with no section.
Taking \(F=\mathbb Q\) or \(F=\mathbb F_p\) for each prime \(p\) gives the last assertion.
\end{proof}

\begin{remark}
Over an absolutely integrally closed local ring, rank three is the least positive rank in which a finite free algebra can fail to admit a retraction.
Let \(A\) be an absolutely integrally closed local ring with residue field \(k\), and let \(C\) be an \(A\)-algebra which is free of rank one or two as an \(A\)-module.
The identity of \(C\otimes_A k\) is nonzero, so it belongs to a \(k\)-basis.
Lifting the other basis element when there is one gives an \(A\)-basis of \(C\): with respect to any \(A\)-basis of \(C\), the matrix of the lifted elements is invertible modulo the maximal ideal, so its determinant is a unit.
In rank one this gives \(C=A\).
In rank two write the basis as \(1,t\) and write \(t^2=u+vt\) with \(u,v\in A\).
Then \(C\cong A[T]/(T^2-vT-u)\), and any root in \(A\) gives the required retraction.

For the cubic algebra of Theorem~\ref{thm:main}, all four coefficients lie in the maximal ideal of \(A\).
Its closed fibre is therefore \(k[\omega,\theta]/(\omega,\theta)^2\) by \eqref{eq:cubic-table}.
A single element of this fibre generates a subalgebra of dimension at most two, since subtracting its scalar part gives an element of square zero.
Hence \(C\) is not of the form \(A[T]/(g)\), and the rank-two argument does not extend to it.
\end{remark}

\begin{remark}[A syntomic variant]\label{rem:syntomic}
The algebra \(C\) of Theorem~\ref{thm:main} is not syntomic over \(A\): its fibre \(k[\omega,\theta]/(\omega,\theta)^2\) over the residue field \(k\) of \(A\) has a two-dimensional socle, so it is not Gorenstein and hence not a complete intersection.
We conjecture that the ring \(A\) in Theorem~\ref{thm:main} can be chosen to be syntomic-local, in the sense that every syntomic covering family of \(\Spec A\) admits a section into one of its members.
The construction above supplies sections for covers defined by a single monic polynomial.
To extend it to arbitrary syntomic covers, one would need to arrange those sections while keeping \(a,b,c,d\) a system of parameters in a four-dimensional local complete intersection at each stage.
Such a ring would show that an fppf covering of a local scheme cannot always be refined by a syntomic covering.
\end{remark}

\section*{Formal verification}

Theorem~\ref{thm:main}, except the description of the residue field, has been formalised in Lean~4 \cite{Lean4} with Mathlib \cite{mathlib}.
The formal statements use only Mathlib's definitions.
The first gives, for each countable field \(F\), a local \(F\)-algebra in which every monic polynomial of positive degree has a root, together with an algebra over it, free of rank three, with no retraction.
The second gives a local ring in which every monic polynomial of positive degree has a root, together with a faithfully flat, finitely presented algebra over it with no retraction.
The formal proof follows Sections~\ref{sec:cubic-obstruction} and~\ref{sec:construction}.
Grothendieck's parafactoriality theorem is taken from Axiom Math's formalisation of the Stacks Project \cite{AxiomStacks}, which is checked by Lean's kernel but, by its authors' account, has not been reviewed by people.
Its definitions occur only in the proof, not in the statements, and the proof uses only Lean's standard axioms \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}.
Besides Lean's own kernel, the independent kernels nanoda, con-ron and con-leche accept the whole proof, dependencies included, and Lean's comparator tool confirms that it proves exactly the statements above with only those axioms.
The geometric description in Section~\ref{sec:cubic-obstruction} and the remarks after the proof of Theorem~\ref{thm:main} are not formalised.
The formalisation is available at \url{https://github.com/zhenlin/fppf-local-rings}; this paper describes commit \texttt{aadbaa6}, release v1.0, archived on Zenodo as \url{https://doi.org/10.5281/zenodo.25093949}.

\section*{Provenance}

The mathematics in this paper, the paper itself and its formalisation were produced by AI systems: Anthropic's Claude (Opus~5.5, with Haiku sub-agents), OpenAI's GPT (GPT-6.2 Astra and Sol, and GPT-6 Luna) and Google's Gemini (Gemini~4 Carbon and Neon).
They worked under the direction of the human contributor, who chose the question and steered the work but did not devise the mathematics.
Claude found the construction and the proof, checked the polynomial identities with Singular, wrote most of the formalisation, and revised the manuscript.
GPT drafted the manuscript and formalised the factorisation of rank-one matrices (Lemma~\ref{lem:rank-one-matrix-factorisation}, together with the Hartogs extension and admissible-stage wiring).
Gemini independently audited the Mathlib-only parts and the pre-build tier-3 bridge, diagnosing eight compile errors whose fixes Claude applied, and contributed to the revision of the manuscript.
Claude and Gemini each reviewed the mathematical proof in the manuscript.
The human contributor understands the statement and its significance but has not followed the algebro-geometric proof.
Confidence in its correctness therefore rests on the formal verification above and on those reviews.
A targeted search of the literature and of MathOverflow found no earlier answer to Schr\"oer's question.

\end{document}